\documentclass[11pt,a4paper]{article}
\usepackage[margin=25.8mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\newcommand{\papertitle}{Projection ranks from countably many flats}
\hypersetup{pdftitle={\papertitle},pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={Assouad dimension, projections, CP distributions, distance sets, 28A80, 28A78},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.6ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent\textcolor{coal}{\textbf{#1.}}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\dA}{\dim_{\mathrm A}}
\newcommand{\dP}{\dim_{\mathrm P}}

\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\av}{av}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries\papertitle\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
For an ergodic dyadic CP distribution, the mean entropy rates of all linear
projections are determined by their values on countably many subspaces.
We compare nearby projections on short blocks of scales, where conditioning
on an exact fibre permits independent addition. For an arbitrary set of
Assouad dimension $s$ in $\R^d$, the $k$-planes with projected Assouad
dimension at most $q<\min(k,s)$ lie in countably many Schubert varieties
of codimension at least $(k-\lfloor q\rfloor)\lceil s-q\rceil$.
The resulting packing dimension bound is sharp whenever the family can be
nonempty. The Euclidean distance set has Assouad dimension at least
$\min(1,s)$ in every dimension, including $d\ge3$ and $0<s<d/2$.\par
\vspace{7pt}
{\footnotesize\color{slate}Developed and written with OpenAI Codex under
Mack Grenfell's direction. This manuscript has had no human mathematical
review or peer review.\par}
\endgroup

\section{Projection ranks and exceptional sets}\label{sec:results}

Let $\mu$ be a random probability on sequences of digits in $\{0,1\}^d$,
and sample an address $\xi$ from $\mu$. On reading the first digit,
condition $\mu$ on that digit and delete it from both the measure and the
address. We assume that the joint law $Q$ is invariant and ergodic under
this operation. This is our symbolic convention for an ergodic dyadic
CP distribution. Put $Z=\sum_{j\ge1}2^{-j}\xi_j$ and $s=H(\xi_1\mid\mu)$
in bits. For a linear subspace $V\le\R^d$ write $P_V$ for orthogonal
projection and define its \emph{projection rank} by
\begin{equation}\label{eq:rank}
 r(V)=\lim_{n\to\infty}\frac1n H\big(\lfloor 2^n P_VZ\rfloor\mid\mu\big).
\end{equation}
The floor acts coordinatewise. Conditional entropy includes the average
over the conditioning data. Call $W$ a \emph{flat} if $r(W')>r(W)$ for
every strict superspace $W'$ of $W$.

\begin{theorem}\label{thm:main}
For every such $Q$ the limits in \eqref{eq:rank} exist. Let $\C$ consist
of all flats $W$ for which
\[
 r(W)-r(T)<\dim W-\dim T \qquad (T\subsetneq W).
\]
Then $\C$ is at most countable, and for every $V\le\R^d$,
\begin{equation}\label{eq:min}
 r(V)=\min_{W\in\C}\big\{r(W)+\dim V-\dim(V\cap W)\big\}.
\end{equation}
In particular the minimum is attained.
\end{theorem}

The affine hulls of the exact fibres detect whether $V$ is a flat.
At a flat, if a sequence of distinct nearby planes approaches $V$
with no excess entropy rate at the scales in Proposition~\ref{prop:rigid},
then some proper $T\subset V$ gives equality in the displayed rank
inequality. This yields a separation argument for $\C$. 

The formula gives an exact description of the sublevel sets of $r$.
For example, a line has rank below $\min(1,s)$ precisely when it lies
in some $W\in\C$ of rank below that threshold. This follows because a
line outside $W$ contributes a whole extra unit in \eqref{eq:min}.
The quantifier over $V$ concerns a function of the law $Q$. We make no
simultaneous assertion about exact dimensionality of projections of
an individual sample.

\topic{Geometric consequences}
For a nonempty $F\subset\R^d$ we use Assouad dimension at all scales.
Thus $\dA F$ is the infimum of $u\ge0$ for which every $\rho$-separated
subset of $F$ in a ball of radius $R$ has cardinality at most
$C_u(R/\rho)^u$, for all $0<\rho<R<\infty$.
No measurability or boundedness is assumed unless stated.
Equip $\Gr(k,d)$ with the metric $\|P_V-P_{V'}\|$ and set $N=k(d-k)$.
We use real Schubert varieties of the form
\[
 \Sigma(W,a)=\{V\in\Gr(k,d):\dim(V\cap W)\ge k-a\}.
\]

\newpage
\begin{theorem}\label{thm:geom}
Let $s=\dA F$, $1\le k<d$ and $0\le q<\min(k,s)$. Put
$m=\lfloor q\rfloor$, $c=\lceil s-q\rceil$ and
\[
 E_{k,q}(F)=\{V\in\Gr(k,d):\dA P_VF\le q\}.
\]
If $c>d-k$ then $E_{k,q}(F)$ is empty. Otherwise it is covered by
countably many Schubert varieties of codimension at least $(k-m)c$, so
\begin{equation}\label{eq:packing}
 \dP E_{k,q}(F)\le N-(k-m)c.
\end{equation}
For every feasible $(d,k,s,q)$ a compact Ahlfors $s$-regular set attains
this bound even in Hausdorff dimension. For $0<s<d$ the sharp bound for
strict drop is
\begin{equation}\label{eq:strict}
 \dP\{V:\dA P_VF<\min(k,s)\}\le N-1-\lfloor |s-k|\rfloor .
\end{equation}
At $s=0,d$ there is no strict drop.
\end{theorem}

For the entropy rank the corresponding set $\{V:r(V)\le q\}$ \emph{equals}
a countable union of these varieties. For $F$ the proof gives only
containment. In particular, on a real analytic curve of planes over a
connected open interval, $E_{k,q}(F)$ is met at most countably often
unless one variety in the cover contains the entire curve.

For a norm $g$ write $D_y^g(F)=\{g(x-y):x\in F\}$ and
$D^g(F)=\bigcup_{y\in F}D_y^g(F)$. Omit $g$ in the Euclidean case.

\begin{theorem}\label{thm:dist}
For every nonempty $F\subset\R^d$ of Assouad dimension $s$,
\begin{equation}\label{eq:distance}
 \dA D(F)\ge\min(1,s).
\end{equation}
The same holds for $D^g(F)$ when $g$ is $C^2$ off the origin and its
unit sphere has positive principal curvatures. For bounded $F$ there
is a single $a\in\overline F$ such that for every $0\le q<\min(1,s)$,
\[
 \{y\in\R^d:\dA D_y(F)\le q\}
\]
lies in a countable union of affine subspaces through $a$ of dimension
at most $d-\lceil s-q\rceil$.
\end{theorem}

For bounded $F$, this gives $\dA D_y(F)\ge\min(1,s)$ almost surely
under any probability vanishing on affine hyperplanes, by taking a
countable sequence of thresholds when $s>0$. The proof of \eqref{eq:distance}
finds good pins on a limiting support and need not give a pin in $F$.

\topic{Prior work}
Furstenberg \cite{Fu} studied dimension conservation via magnification.
Hochman and Shmerkin proved lower semicontinuity and almost-everywhere
maximality of the CP-chain projection function
\cite[Theorem~8.2]{HS}. For exact dimensionality at a fixed projection
see Hochman \cite[Theorem~1.22]{H}. Wu proved planar countability for
ergodic CP distributions and for Assouad projections of arbitrary planar
sets \cite[Theorems~1.5 and~1.15]{Wu}. Our comparison of projections at
separation $2^{-n}$ down to resolution $2^{-2n}$ comes from
\cite[\S4.3]{Wu}. We work inside this range with blocks of fixed length.
Repeated addition then detects the entire subspace swept out by a fibre.
For the use of Gaussian approximation in repeated convolutions see
Hochman \cite[\S\S4.3--4.4]{HI}.

For an algebraic precedent to \eqref{eq:min} see the reconstruction of
$q$-matroids from cyclic flats \cite[Proposition~2.26 and (5)]{AB}.
Here both the underlying field and the ranks are real.

Fraser proved the almost-everywhere Assouad projection bound in all
dimensions \cite[Theorem~2.9]{F}. Selmi computed the strict exceptional
dimension for relatively open pieces of linear spaces and exhibited
the obstruction to the proposed bound $k(d-1-k)$ for $k\ge2$
\cite[Theorem~3.1 and Corollary~3.2]{Selmi}. Formula~\eqref{eq:strict}
agrees with that computation at integral source dimensions.
For the Schubert dimension calculation and a related product example
in the Hausdorff setting see Gan \cite[\S6.2, Lemma~36 and
Proposition~37, Type~2]{Gan}.

For distances, Fraser proved the planar result, an estimate in terms
of projection exceptions in higher dimensions and a pinned theorem
\cite[Theorems~3.1, 3.3 and~3.6]{FN}. For $d\ge2$, Shmerkin and Wang obtained
$\dA D(F)=1$ for $s\ge d/2$ \cite[Corollary~8.1]{SW}.
For $d\ge3$ and $0<s<d/2$, Theorem~\ref{thm:dist} gives the Euclidean
lower bound $\min(1,s)$. We use the location of exceptional lines even when
their parameter set has dimension larger than $s$. For earlier
extensions to other norms see Fraser \cite[\S3.1.2]{FN} and
Shmerkin and Wang \cite[\S8.1]{SW}.

\section{Conditioning on an exact projection}\label{sec:fibre}

Write $\Omega=\A^{\mathbb N}$, $\A=\{0,1\}^d$, with the product
topology. Let $\mathcal P(\Omega)$ carry the weak topology. The evaluation
$z(\xi)=\sum_{i\ge1}2^{-i}\xi_i$ is continuous and we retain all addresses
of boundary points. For a word $u$ of positive cylinder mass write
$\mu^u$ for the law of the remaining digits. With $\sigma$ the shift,
magnification is the Borel map
\[
 M(\mu,\xi)=(\mu^{\xi_1},\sigma\xi)
\]
on $\mathcal P(\Omega)\times\Omega$, defined arbitrarily by a fixed
value on zero-mass choices. A law is \emph{adapted} if the conditional
law of $\xi$ given $\mu$ is $\mu$. A CP law is adapted and $M$-invariant.
Throughout the proof of Theorem~\ref{thm:main} our original law $Q$ is also ergodic.

Use the notation $[Y]_n=\lfloor 2^nY\rfloor$,
$H_n(Y\mid T)=H([Y]_n\mid T)$, with $H_n(Y)$ for trivial conditioning.
We repeatedly use the following grid estimates. If
$\|Y-Y'\|\le C2^{-n}$, either index determines the other up to a
bounded number of choices. Thus the two entropies differ by $O_C(1)$,
also conditionally. Translating by a vector known under the conditioning
costs at most one bit per coordinate, by the same overlap argument.
A fixed linear map sends one cell into boundedly many cells at the
same resolution, so it increases entropy by at most a constant.
A linear inverse on the image gives the reverse bound when available.
In particular two matrices with the same row space give entropies
differing by $O(1)$, since each factors through the other.

Let $u_j=\xi_1\cdots\xi_j$, $\mu_j=\mu^{u_j}$,
$Z_j=z(\sigma^j\xi)$ and $2^j Z=a_j+Z_j$, where $a_j$ is integral and
determined by $u_j$. At $j=0$ take the empty word and $a_0=0$.
Fix a matrix $D$ and put $X=DZ$. Use a regular conditional probability
$\eta=\eta(\mu,X)=\Law(\xi\mid\mu,X)$ on the symbolic space. All
disintegrations below are on standard Borel spaces, with identities
understood almost surely for the fixed map.

\begin{lemma}\label{lem:fibre}
The pair $(\eta,\xi)$ has an ergodic CP law. If $a=H(\xi_1\mid\mu,X)$,
then
\begin{equation}\label{eq:words}
 H(u_j\mid\mu)=js,\qquad H(u_j\mid\mu,X)=ja.
\end{equation}
For fixed $\ell\ge1$ let $p_j$ be the conditional probability vector of
$\xi_{j+1}\cdots\xi_{j+\ell}$ given $(\mu,u_j,X)$, and $p_{j,n}$ the
vector given $(\mu,u_j,[X]_{j+n})$. Then
\begin{equation}\label{eq:approx}
 \lim_{n\to\infty}\sup_{j\ge0}\E\|p_j-p_{j,n}\|_1=0 .
\end{equation}
\end{lemma}

\begin{proof}
Given $(\mu,u_j)$, the tail has law $\mu_j$ and specifying $X$ is
equivalent to specifying $DZ_j=2^jX-Da_j$. Disintegrating that tail
therefore gives
\begin{equation}\label{eq:tail}
 \Law(\sigma^j\xi\mid\mu,u_j,X)=\eta(\mu_j,DZ_j)=:\eta_j .
\end{equation}
Indeed the kernel on the right disintegrates $\mu_j$ over its image
under $D\circ z$ for almost every $\mu_j$, since $\mu_j$ has the same
distribution as $\mu$. The left side is also $\eta^{u_j}$, by
conditioning first on $(\mu,X)$. Thus the map $(\mu,\xi)\mapsto(\eta,\xi)$
commutes almost surely with $M$. Its image law is adapted by the tower
property and ergodic by the factor property. The chain rule and stationarity
of both laws give \eqref{eq:words}.

By \eqref{eq:tail}, $p_j$ is a fixed measurable function of
$(\mu_j,DZ_j)$, a pair of fixed distribution. Approximate that function
in mean $\ell^1$ norm within $\delta$ by a continuous vector function
$f$ on $\mathcal P(\Omega)$ times a sufficiently large compact box.
The coarse data give $\mu_j$ and
$\widehat x=2^{-n}[X]_{j+n}-Da_j$, within $O(2^{-n})$ of $DZ_j$ in
the second coordinate. Enlarge the box to include all these estimates.
Since $p_{j,n}$ is the conditional expectation of $p_j$ given the
coarse data,
\[
 \E\|p_j-p_{j,n}\|_1
 \le 2\E\|p_j-f(\mu_j,\widehat x)\|_1
 \le 2\delta+2\omega_f(O(2^{-n})),
\]
where $\omega_f$ is a modulus of continuity. This proves
\eqref{eq:approx} without an alignment assumption on the grids.
\end{proof}

\topic{The entropy rate}
Given $(\mu,u_n)$ the index $[X]_n$ has only boundedly many possibilities.
Expanding the joint entropy of $u_n$ and $[X]_n$ in both orders gives
\[
 H_n(X\mid\mu)
 =ns-\sum_{j=0}^{n-1} H(\xi_{j+1}\mid\mu,u_j,[X]_n)+O_D(1).
\]
For remaining depth $n-j\to\infty$ the summands tend uniformly to
$a$ by \eqref{eq:approx} with $\ell=1$ and uniform continuity of
finite-alphabet entropy. Their average tends to $a$ since they are
bounded by $d$. The grid estimates now yield
\begin{equation}\label{eq:rate}
 r(\row D)=\lim_{n\to\infty}n^{-1}H_n(DZ\mid\mu)
          =s-H(\xi_1\mid\mu,DZ).
\end{equation}
In particular $r(0)=0$ and $r(\R^d)=s$, since $[Z]_n$ and $a_n$
differ by at most one in each coordinate and $a_n$ encodes $u_n$.
Extending a basis of $T$ to one of $V$ adds at most $n+O(1)$
bits per new coordinate. Hence
\begin{equation}\label{eq:growth}
 0\le r(V)-r(T)\le\dim V-\dim T\qquad (T\subseteq V).
\end{equation}

\begin{lemma}\label{lem:closure}
Put $V=\row D$. The affine hull of $\supp(z_*\eta)$ is almost surely
parallel to a fixed subspace $U\subseteq\ker D$. For $V'\supseteq V$,
\begin{equation}\label{eq:closure}
 r(V')=r(V)\quad\Longleftrightarrow\quad V'\subseteq U^\perp .
\end{equation}
Thus $U^\perp$ is the largest extension of $V$ of the same rank, called
its closure, and $V$ is a flat exactly when $U=\ker D$.
\end{lemma}

\begin{proof}
The direction of the affine hull is the range of the covariance matrix,
hence measurable. It lies in $\ker D$ by conditioning. Passing to a
positive child can only decrease the direction by inclusion, since
evaluation on a cylinder is a homothety of tail evaluation. Stationarity
forces equality of dimensions, hence equality of subspaces, almost
surely. Ergodicity gives a constant direction.

Write $X'=D'Z$ for $\row D'=V'$, so $X$ is a function of $X'$.
By \eqref{eq:words} and \eqref{eq:rate},
\[
 I(u_j;X'\mid\mu,X)=j\big(r(V')-r(V)\big).
\]
If the ranks agree, then conditionally on $(\mu,X)$ every prefix is
independent of $X'$. Cylinders generate the entire address, so $X'$
is conditionally independent of itself and its conditional law is a
point mass. Conversely such constancy makes the mutual information
zero. By continuity, constancy holds exactly when $D'$ annihilates the
direction of the fibre support.
\end{proof}

\section{Entropy of sums of independent samples}\label{sec:sums}

The next lemma will be applied to the fibre law. Independence is
conditional on one common random measure. The child measures arising
at a given depth need not be independent.

\begin{lemma}\label{lem:clt}
Let $(\eta,\xi)$ have any stationary adapted CP law and let $B$ be a
fixed linear map. Suppose the affine hull of $\supp((B\circ z)_*\eta)$
is almost surely parallel to a fixed $w$-dimensional space $W$.
Given $\eta$, let $Y_1,\ldots,Y_L$ be independent with law $z_*\eta$.
Then
\begin{equation}\label{eq:clt}
 \liminf_{L\to\infty}\liminf_{\ell\to\infty}
 \frac1\ell H_\ell\left(\sum_{i=1}^L BY_i\,\middle|\,\eta\right)\ge w .
\end{equation}
\end{lemma}

\begin{proof}
Assume $w>0$ and project to orthonormal coordinates on $W$, denoting the
resulting map by $B_0$. It suffices to bound the entropy of
$S=L^{-1/2}\sum_i B_0Y_i$ from below since this change increases entropy
by at most $O_L(1)$. Realize each $Y_i$ by an independent address
given $\eta$. For $0<\eps<1/2$ choose $b>0$ so that the covariance
of $B_0z$ under $\eta$ dominates $2bI$ with probability at least
$1-\eps$. This is possible by the affine hull hypothesis.

Let $G_t$ record $\eta$ and all $L$ prefixes of length $t$.
Conditionally the tails are independent, and each random tail law has
the original marginal distribution by stationarity. The expected
fraction of tail laws failing the covariance bound is at most $\eps$.
With probability at least $1-2\eps$ at least half satisfy it.
On this event, conditionally on $G_t$,
\[
 T=2^tS-\E(2^t S\mid G_t)
\]
is a sum of independent centred vectors of norm at most $C/\sqrt L$
and its covariance lies between $bI$ and $C^2 I$. Both upper bounds hold even on the bad event, uniformly in $t,L$.

For fixed $h\ge1$ and all sufficiently large $L$, uniformly in these
good conditional laws, every cube of side $2^{-h}$ has probability at
most $C_b2^{-wh}$ under $T$, with $C_b$ independent of $h$. Indeed,
from a violating sequence with $L\to\infty$ extract a subsequence of
covariances converging to $\Gamma\ge bI$. The summand bound gives
the Lindeberg condition in each direction, so the triangular-array
central limit theorem and Cram\'er--Wold give convergence to
$N(0,\Gamma)$. Escaping cube centres give vanishing mass by the
second moment bound. For converging centres, enclose the cubes in
arbitrarily small fixed enlargements of the closed limiting cube and
use weak convergence. The limiting upper bound is
$(2\pi b)^{-w/2}2^{-wh}$, so taking $C_b$ strictly larger suffices.

The conditional entropy of $[S]_t$ given $G_t$ is bounded uniformly.
Indeed, subtracting the integer part of the conditional mean of
$2^t S$ leaves an index of bounded second moment. Its entropy is at
most its cross entropy against the probability on $\mathbb Z^w$
proportional to $(1+\|v\|)^{-w-2}$, which is bounded by that moment
and a constant. On the good event the cube bound gives fine entropy
at least $wh-\log_2 C_b$ for each conditional law. By nesting,
\begin{align*}
 H([S]_{t+h}\mid [S]_t,\eta)
 &\ge H([S]_{t+h}\mid G_t)-H([S]_t\mid G_t)\\
 &\ge (1-2\eps)(wh-\log_2 C_b)-O(1).
\end{align*}
Sum over $t=0,h,\ldots,(\lfloor\ell/h\rfloor-1)h$, divide by $\ell$
and take the lower limit in $\ell$. The bound so obtained holds for
every $L\ge L_0(h,b)$. Take the lower limit in $L$, then let $h$
increase and $\eps$ decrease to zero.
\end{proof}

\section{What two nearby projections force}\label{sec:rigid}

Let $D$ have full row rank $k$, put $V=\row D$, $r_0=r(V)$ and
$X=DZ$, and let $U$ be the direction in Lemma~\ref{lem:closure}.
At resolution $2^{-n}$ the maps $D$ and $D+2^{-n}B_n$ differ by
only a bounded number of cells on the unit cube when $B_n$ stays
bounded. During the next $n$ levels the perturbation can reveal
information about the fibres of $D$. The following statement identifies
what happens if it gives no net increase in the rate.

\begin{proposition}\label{prop:rigid}
Suppose that along a sequence of integers $n\to\infty$ we have
$B_n\to B$ in $\R^{k\times d}$ and
\begin{equation}\label{eq:hyp}
 H_{2n}\big((D+2^{-n}B_n)Z\mid\mu\big)\le 2nr_0+o(n).
\end{equation}
Let $W=BU$, $w=\dim W$ and let $P$ project orthogonally onto
$W^\perp$ in $\R^k$. Then
\begin{equation}\label{eq:rigid}
 r_0=r(\row(PD))+w .
\end{equation}
\end{proposition}

\begin{proof}
Since $D$ is onto, $\row(PD)$ has codimension $w$ in $V$.
The upper bound in \eqref{eq:rigid} follows from \eqref{eq:growth}.
For the opposite bound fix a positive integer $\ell$. For $0\le j<n$
write $t=n+j$ and
\[
 T_j=(\mu,u_j,[X]_t),\qquad R_j=2^tX-[X]_t,\qquad Y_j=Z_j.
\]
Here $\av_j$ denotes the average over these $n$ choices. Constants
in $O(1)$ below are independent of $j,n,\ell$, with $D$ and the
bounded sequence of perturbations fixed. The errors $o_n(1)$ are for
fixed $\ell$ and any fixed number of summands.

\topic{The upper bound on a short block}
Put $X'=(D+2^{-n}B_n)Z$. The identity
\[
 2^tX'=[X]_t+B_n a_j+R_j+B_nY_j
\]
shows that $H([X']_t\mid T_j)=O(1)$. The first two terms on the
right are known under $T_j$. Translating, then adjoining $[X']_t$
and dropping conditioning, gives
\begin{align*}
 H_\ell(R_j+B_nY_j\mid T_j)
 &\le H([X']_{t+\ell}\mid T_j)+O(1)\\
 &\le H([X']_{t+\ell}\mid [X']_t,\mu)+O(1).
\end{align*}
At depth $n$ the grid estimates give
$H_n(X'\mid\mu)=H_n(X\mid\mu)+O(1)=nr_0+o(n)$.
In the sum over $j$ each one-level entropy increment from $n$ to $2n$
appears at most $\ell$ times. The remaining increments contribute at
most $k\ell^2$ in total. Thus the average of the last conditional
entropy is at most
\[
 \frac{\ell}{n}\big(H_{2n}(X'\mid\mu)-H_n(X'\mid\mu)\big)
 +\frac{k\ell^2}{n}\le\ell r_0+o_n(1)
\]
by \eqref{eq:hyp}. For sufficiently large $n$ the difference
$(B_n-B)Y_j$ has norm at most $2^{-\ell}$ for every $j$. Consequently
\begin{equation}\label{eq:block}
 \av_j H_\ell(R_j+BY_j\mid T_j)\le\ell r_0+O(1)+o_n(1).
\end{equation}

\topic{The part already visible}
For $J=I$ or $P$, we have
\begin{equation}\label{eq:retain}
 H_\ell(JR_j\mid T_j)\ge H_\ell(JDZ\mid\mu)-O(1).
\end{equation}
Indeed, condition further on $u_t$ and translate by the known
$J[X]_t-JDa_t$ to obtain $JDZ_t$. Removing $[X]_t$ from the
conditioning increases entropy by at most $H([X]_t\mid\mu,u_t)=O(1)$.
The remaining entropy equals $H_\ell(JDZ\mid\mu)$ since the law
of the tail given $(\mu,u_t)$ is $\mu_t$ and $\mu_t$ has the original
marginal law.

\topic{Replacing the joint law}
Let $\alpha_j=\Law(R_j\mid T_j)$ and use the exact fibre $\eta_j$
from \eqref{eq:tail}. After fixing $\mathcal G_j=(\mu,u_j,X)$ draw
$A$ and $Y$ independently with laws $\alpha_j$ and $z_*\eta_j$.
Write $H_\ell^*$ for entropy under these fixed product laws, so that
$\E H_\ell^*$ averages only after computing the entropy. We claim
\begin{equation}\label{eq:replace}
 \E H_\ell^*(A+BY)\le H_\ell(R_j+BY_j\mid T_j)+O(1)+o_n(1)
\end{equation}
uniformly in $j$.

To see this, let $I_j=[R_j]_\ell$, let $v_j$ be the first $\ell$
symbols of the tail at $j$, and set $\beta_j=\Law(I_j\mid T_j)$.
Write $p=p_j$, $p'=p_{j,n}$ from Lemma~\ref{lem:fibre}. Since $I_j$
is known under $\mathcal G_j$, the conditional joint probabilities are
\[
 \Prob(I_j=i,v_j=v\mid T_j)
 =\E\big({\bf1}_{\{I_j=i\}}p(v)\mid T_j\big).
\]
Subtract $\beta_j(i)p'(v)$ and sum absolute values. The resulting
$\ell^1$ distance is at most $\E(\|p-p'\|_1\mid T_j)$. Replacing
$\beta_j\otimes p'$ by $\beta_j\otimes p$ costs another
$\|p-p'\|_1$. Thus the mean distance from the conditional joint law
to this last random product tends to zero by \eqref{eq:approx}.

Map $(i,v)$ to the level-$\ell$ index of
$2^{-\ell}i+B\sum_{a=1}^{\ell}2^{-a}v_a$. This is a map of fixed
finite alphabets for fixed $\ell$. The expected entropy difference
tends to zero by uniform continuity and boundedness. Restoring the
discarded digits changes the vectors by $O(2^{-\ell})$ and hence the
entropies by $O(1)$ on both sides. This proves \eqref{eq:replace}.
Only the short digit word was compared with an independent sample.

\topic{Adding several copies}
Under the same product laws let $Y^{(1)},\ldots,Y^{(L)}$ be independent
copies of $Y$, independent of $A$, and set $S_L=\sum_i BY^{(i)}$.
We use two estimates
\begin{align}
 H_\ell^*(A+S_L)
 &\le L H_\ell^*(A+BY)-(L-1)H_\ell^*(A)+O_L(1),\label{eq:add}\\
 H_\ell^*(A+S_L)
 &\ge H_\ell^*(PA)+H_\ell^*(S_L)-O(1).\label{eq:direct}
\end{align}
For \eqref{eq:add} we use submodularity for sums
\cite[Theorem~I]{Mad}. For independent finite-valued integer vectors $M_0,N_0,N_1$ the
increment from adding $N_1$ to $M_0+N_0$ equals
$I(N_1;M_0+N_0+N_1)$, which is at most $I(N_1;M_0+N_1)$ by data
processing. Apply this successively to the indices of $A$ and of
$BY^{(i)}$. The sum of indices differs from the index of the sum by
at most $L$ in each coordinate, giving \eqref{eq:add}.
For \eqref{eq:direct} use orthogonal coordinates along $W^\perp$
and $W$. Since $S_L$ lies in a fixed translate of $W$ under each
product law, the first coordinate block gives $PA$ up to translation.
For the second block condition further on the whole of $A$. This
leaves the entropy of the $W$ coordinates of $S_L$ up to translation,
by independence. The changes of grid and the fixed complementary
coordinate of $S_L$ cost only $O(1)$.

\topic{Order of limits}
We have $\E H_\ell^*(JA)=H_\ell(JR_j\mid T_j)$ for $J=I,P$.
Also $\eta_j$ has the law of $\eta$ for each $j$.
Average \eqref{eq:add} and \eqref{eq:direct} over the data and $j$,
using \eqref{eq:block}, \eqref{eq:retain} and \eqref{eq:replace}.
With $\widetilde Y_i$ independent of one another given $\eta$, each
of conditional law $z_*\eta$, this gives
\begin{align*}
 &H_\ell(PDZ\mid\mu)
   +H_\ell\left(\sum_{i=1}^L B\widetilde Y_i\,\middle|\,\eta\right)\\
 &\hspace{18mm}\le L\ell r_0-(L-1)H_\ell(DZ\mid\mu)+O_L(1)+o_n(1).
\end{align*}
First let $n\to\infty$ with $\ell,L$ fixed. Divide by $\ell$ and let
$\ell\to\infty$ with $L$ fixed. By \eqref{eq:rate} the right side
tends to $r_0$. Finally take the lower limit in $L$. The image of the
fibre has affine direction $BU$, so Lemma~\ref{lem:clt} gives
$r(\row(PD))+w\le r_0$.
\end{proof}

\section{Countability and the minimum formula}\label{sec:count}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $0<k<d$. In one of the finitely many coordinate charts obtained
by permuting columns write $D_A=(I_k,A)$ and $V_A=\row D_A$.
For $V_A\in\C$ there exist integers $J,N_0\ge1$ such that whenever
$n\ge N_0$ and $2^{-n-1}<\|A'-A\|\le2^{-n}$,
\begin{equation}\label{eq:gap}
 (2n)^{-1}H_{2n}(D_{A'}Z\mid\mu)>r(V_A)+3/J .
\end{equation}
Indeed, failure would give a sequence with $J\to\infty$, $n\to\infty$
and the reverse weak inequality. Pass to a subsequence along which
$2^n(A'-A)\to B'\ne0$. Apply Proposition~\ref{prop:rigid} with
$B=(0,B')$. As $V_A$ is a flat, $U=\ker D_A=\{(-Av,v):v\in\R^{d-k}\}$.
Thus $BU\ne0$ and \eqref{eq:rigid} gives equality in the upper
growth bound for a proper subspace of $V_A$, a contradiction.

Increase $N_0$ so that the normalized entropy at $A$ itself is at most
$r(V_A)+1/J$ for every $n\ge N_0$. Group the centres by $J,N_0$
and $\lfloor Jr(V_A)\rfloor$. Two different centres of the same group
at distance at most $2^{-N_0}$ would contradict \eqref{eq:gap} by
using the second centre's own bound at the corresponding $n$.
Each group is separated in a separable space and hence countable.
The dimensions $0,d$ each contribute at most one subspace.

For arbitrary $V$ choose $T\subseteq V$ of least dimension satisfying
$r(V)-r(T)=\dim V-\dim T$. Here $V$ itself is admissible.
No proper subspace of $T$ can give equality in the upper growth bound
inside $T$, by addition of the two equalities. Take $W$ to be its
closure from Lemma~\ref{lem:closure}. If $W'\subsetneq W$ gave
equality inside $W$, then
\begin{align*}
 \dim W-\dim W' &=r(T)-r(W')\le r(T)-r(T\cap W')\\
 &\le\dim T-\dim(T\cap W')\le\dim W-\dim W'.
\end{align*}
This forces equality at a proper subspace of $T$, since the common
difference is positive. Hence $W\in\C$. For every $W_0$, growth from
$V\cap W_0$ to $V$ gives
$r(V)\le r(W_0)+\dim V-\dim(V\cap W_0)$.
For $W_0=W$ the right side is at most $r(T)+\dim V-\dim T=r(V)$
because $T\subseteq V\cap W$. This proves \eqref{eq:min}.
\end{proof}

\section{A single law for all projections of a set}\label{sec:transfer}

For $\mu\in\mathcal P(\Omega)$ let $K_\mu=z(\supp\mu)=\supp(z_*\mu)$.
Say that a compact set $K$ is \emph{approximable from} a nonempty
set $F$ if for every $\delta>0$ there exist $b\in\R^d$ and $t>0$ with
\begin{equation}\label{eq:approxF}
 \sup_{x\in K}\operatorname{dist}\big(x,(F-b)/t\big)<\delta .
\end{equation}
This asks for approximation from one side only. It is equivalent to
the analogous condition for each finite subset, by taking finite nets.

If $K$ is approximable from $F$ then $\dA K\le\dA F$. Indeed any
finite $\rho$-separated configuration in a ball of radius $R>\rho$
can be matched in a copy of $F$ with errors less than $\rho/4$.
The new separation is at least $\rho/2$ and the new radius at most
$2R$. Thus the packing estimates for $F$ transfer with uniform
constants. The same reasoning applies to linear images and distance
sets, since we can approximate finitely many preimages or pairs at
once. In particular
\begin{equation}\label{eq:mono}
 \dA P_VK\le\dA P_VF,\qquad \dA D^g(K)\le\dA D^g(F).
\end{equation}
More precisely, $P_VK$ is approximable from $P_VF$ and $D^g(K)$ from
$D^g(F)$, using homogeneity of the norm.

The class of probabilities with $K_\mu$ approximable from $F$ is
closed. Under weak convergence, each point of the limiting support
is approached by points of the converging supports, by testing open
neighbourhoods. Apply this simultaneously to a finite net and then
use \eqref{eq:approxF}. The argument also proves closedness if
$(b,t)$ is restricted to any fixed nonempty set of admissible pairs.
Without restrictions the class is preserved by positive-mass children,
since $K_{\mu^u}\subseteq 2^{|u|}K_\mu-a_u$ with $a_u$ the prefix
integer vector.

\begin{proposition}\label{prop:transfer}
Let $F\subset\R^d$ have $s=\dA F>0$. There exists an ergodic CP law
$Q$ of one-symbol entropy $s$ such that $K_\mu$ is approximable from
$F$ for every $\mu$ in the support of its measure marginal. In
particular, for this one law
\begin{equation}\label{eq:lower}
 \dA P_VF\ge r(V)\quad\text{for all }V.
\end{equation}
If $F$ is bounded, the approximations can be taken with arbitrarily
small $t$.
\end{proposition}

\begin{proof}
Choose $0<s_i<s$ tending to $s$. By failure of the packing bound at
$s_i$, there are finite $\rho_i$-separated sets in $F$ in balls of
radius $R_i>\rho_i$ with cardinality greater than
$i(R_i/\rho_i)^{s_i}$. Euclidean packing forces $R_i/\rho_i\to\infty$.
Set $n_i=\lceil\log_2(R_i/\rho_i)\rceil$. We have at least
$2^{(s-o(1))n_i}$ points separated by $2^{-n_i}R_i$. For bounded
$F$ we can now reduce any $R_i>\operatorname{diam} F$ to that
diameter and recenter at a point of $F$, keeping $n_i$.

Normalize the enclosing cubes of side $2R_i$ to the unit cube and
lift the uniform point probabilities to measures $\mu^{(i)}$ on
$\Omega$, choosing one address per point. Each level-$n_i$ cylinder
contains only $O_d(1)$ of the chosen addresses,
since the normalized separation is at least $2^{-n_i-1}$. Thus
$H_{\mu^{(i)}}(u_{n_i})\ge(s-o(1))n_i$. Set
\[
 Q_i=\frac1{n_i}\sum_{j=0}^{n_i-1}
 (M^j)_*\big(\delta_{\mu^{(i)}}\otimes\mu^{(i)}\big).
\]
Each summand is adapted, by conditioning on prefixes. Compactness
gives a subsequential weak limit $Q_0$. Adaptation passes to the limit
by testing continuous functions $f(\mu,\xi)$ against the continuous
functions $\int f(\mu,\omega)\,d\mu(\omega)$. The map $M$ is continuous
where the chosen first cylinder has positive mass, a full set for
$Q_0$. Thus $M_*Q_i\to M_*Q_0$ along the subsequence, and telescoping
gives invariance. All supports remain approximable by closedness.
In the bounded case the available $t$ at level $j$ is $2R_i2^{-j}$,
which tends to zero in probability for uniform $j<n_i$. Apply
closedness with $t<1/h$ for each integer $h\ge1$ to obtain the last
assertion for $Q_0$-almost every measure.

The integral of the continuous function $\mu\mapsto H_\mu(\xi_1)$
against $Q_i$ equals $H_{\mu^{(i)}}(u_{n_i})/n_i$ by the chain rule.
Hence $Q_0$ has one-symbol entropy at least $s$. For every stationary
adapted law on approximable supports the reverse inequality holds.
Indeed on each $K_\mu$ the packing bound at any $u>s$ gives a cover
by $O_u(2^{nu})$ balls of radius $2^{-n}$ with constants uniform in
$\mu$, by the configuration argument. Each such ball meets only
boundedly many closed level-$n$ dyadic cubes. Each positive word
corresponds to one of those cubes. The mean word entropy is therefore
at most $nu+O_u(1)$ and equals $n$ times the one-symbol entropy.
Let $n\to\infty$ and then $u\downarrow s$.

For clarity, adaptation persists in the ergodic decomposition of
$Q_0$. For an invariant event $A$ let $h(\mu)=\Prob(A\mid\mu)$.
By invariance of $A$ and the conditional tail law,
$\Prob(A\mid\mu,u_j)=h(\mu_j)$. These conditional expectations
converge almost surely to the indicator of $A$ by martingale convergence
and have constant distribution. Thus $h$ is zero or one almost surely
and $A$ is measurable modulo null sets in the measure coordinate.
Conditioning on the invariant sigma field preserves the adaptation
identity, first for a countable dense set of continuous test functions
and then for all of them. The ergodic decomposition theorem therefore
gives adapted components almost surely. The closed support conditions
also pass to almost every component. The entropy integral is affine,
so the upper bound forces equality almost everywhere. Select one such
component $Q$. Its measure marginal is supported on the indicated
closed classes.

Finally, for any fixed matrix $D$, if every $DK_\mu$ in this support
is approximable from a set $E$, then
\begin{equation}\label{eq:entropytransfer}
 r(\row D)\le\dA E .
\end{equation}
Indeed the images have uniformly bounded diameter and at most
$O_u(2^{nu})$ occupied grid cells at level $n$ for any $u>\dA E$,
using the same packing argument. Bound entropy by the logarithm of
this number and use \eqref{eq:rate}. Taking $D=P_V$ proves
\eqref{eq:lower}.
\end{proof}

\section{Exceptional planes and sharp examples}\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{thm:geom}]
For any law of entropy $s$ as in Theorem~\ref{thm:main}, the attained
minimum gives
\begin{equation}\label{eq:union}
 \{V\in\Gr(k,d): r(V)\le q\}
 =\bigcup_{W\in\C}\Sigma(W,\lfloor q-r(W)\rfloor).
\end{equation}
For the law in Proposition~\ref{prop:transfer}, the left side contains
$E_{k,q}(F)$. Growth from $V$ to $\R^d$ gives $s-r(V)\le d-k$,
which proves emptiness when $c>d-k$.

Fix a nonempty term on the right and set $b=d-\dim W$,
$a=\lfloor q-r(W)\rfloor$. The condition defining $\Sigma(W,a)$
is $\rank(P_V|_{W^\perp})\le a$, by taking the adjoint.
We have $0\le a\le m<k$ and $b-a\ge c$ since $s-r(W)\le b$.
For rank $i\le a$, choose $V\cap W$ of dimension $k-i$, the image
$P_{W^\perp}V$ of dimension $i$ and a linear map from that image
to $W/(V\cap W)$ specifying the graph modulo the intersection.
In Grassmannian charts these choices are smooth coordinates, with
dimension
\[
 (k-i)(d-b-k+i)+i(b-i)+i(d-b-k+i)=N-(k-i)(b-i).
\]
Indeed locally the two chosen spaces are graphs and the last map is
an unrestricted matrix, recovered smoothly by solving with a nonzero
minor. Such smooth strata have both Hausdorff and packing dimension
equal to their manifold dimension, by countable local bi-Lipschitz
charts. Their codimensions are at least $(k-m)c$. Countable stability
of packing dimension proves \eqref{eq:packing}. Along a real analytic
curve the rank condition is the vanishing of finitely many analytic
minors of $P_V|_{W^\perp}$. Unless all vanish identically, their common
zeros are at most countable. This gives the curve assertion.

\topic{Sharpness at a fixed threshold}
Compare Gan's product construction
\cite[\S6.2, Proposition~37, Type~2]{Gan}.
Assume $c\le d-k$. Take a $b$-plane $B$ with $b=m+c$ and put
$s_0=\min(b,s)$, $\delta=s-s_0$. Then
\[
 m<s_0\le b,\qquad 0\le\delta\le q-m<1,\qquad b\le d-1 .
\]
Choose a compact Ahlfors $s_0$-regular product in $B$. If $\delta>0$,
multiply it by a compact $\delta$-regular Cantor set in one perpendicular
line. Here $u$-regularity means a probability on the set assigns mass
comparable to $\rho^u$ to all balls centred there, up to its diameter.
For integral dimensions use unit cubes. For a fractional part
$\gamma\in(0,1)$ use the two end intervals of relative length
$\lambda=2^{-1/\gamma}<1/2$ at each step with equal masses.
At $\lambda^j\le\rho<\lambda^{j-1}$ a ball centred on the Cantor
set contains a level-$j$ interval's mass and meets boundedly many
such intervals, proving regularity. Products preserve regularity with
exponents added by comparison with product balls. Disjoint small balls
give the Assouad upper bound for a regular set, and covering its full
mass by small balls gives the reverse bound. Our product $F$ thus has
$\dA F=s$.

The stratum $\rank(P_V|_B)=m$ exists. Take $m$ dimensions in $B$
and $k-m$ in $B^\perp$, possible since $c\le d-k$. Its codimension is
$(k-m)(b-m)$ by the computation with $W=B^\perp$. On this stratum
the image lies in a bounded part of the $m$-plane $P_VB$ plus the
projected Cantor factor if present. If that factor is absent or projects into
$P_VB$ the dimension is at most $m$. Otherwise an invertible linear
change on the span gives containment in a bounded cube times a
scaled Cantor set. Hence $\dA P_VF\le m+\delta\le q$ throughout the
stratum. This proves sharpness in Hausdorff dimension.

\topic{Strict drop}
Take countably many $q$ increasing to $\min(k,s)$ from below.
For $s\le k$ and $q$ sufficiently near $s$, we have
$m=\lceil s\rceil-1$, $c=1$.
For $s>k$ and $q$ sufficiently near $k$ we have $m=k-1$ and
$c=\lfloor s-k\rfloor+1$. Thus $(k-m)c=1+\lfloor|s-k|\rfloor$
eventually, and earlier thresholds give no larger exceptional sets.
For $0<s<d$ these last parameters are feasible, so the same examples
attain \eqref{eq:strict}. Nonnegativity handles $s=0$, and
$s-r(V)\le d-k$ handles $s=d$.
\end{proof}

\section{Distance sets and pins}\label{sec:pins}

Assume $s>0$, take $Q$ from Proposition~\ref{prop:transfer} and let
$\mathcal S$ be the support of its measure marginal. Applying
Lemma~\ref{lem:closure} to the zero map, we see that the affine hull
$A_\mu$ of $K_\mu$ has a fixed direction $L$ almost surely. This
direction is nonzero since $s>0$ and a point support has entropy rate
zero. Write $\lambda_\mu=z_*\mu$.

\begin{lemma}\label{lem:typical}
For almost every $\mu$ both statements below hold.
\begin{enumerate}
\item On any relatively open part of $A_\mu$, the regular zeros of
any real $C^1$ function have $\lambda_\mu$-measure zero. Here regular
means that the derivative on $L$ is nonzero.
\item For $\mu$-almost every address, at $x=z(\xi)$ every map $f$ to a finite-dimensional Euclidean
space defined on an open neighbourhood $O$ of $x$ and differentiable
at $x$ satisfies
\begin{equation}\label{eq:deriv}
 \dA f(K_\mu\cap O)\ge r(\row Df(x)).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The covariance of $\lambda_\mu$ restricted to directions in $L$ is
positive definite almost surely. Choose $b>0$ such that the event
that this covariance dominates $bI_L$ has positive probability.
By the ergodic theorem and adaptation, for almost every $\mu$ and
$\mu$-almost every address the successive $\mu_j$ visit this event
infinitely often. Fix such a $\mu$.

Suppose some regular zero set has positive measure. Choose an address
over the set with the recurrence just obtained and such that the
conditional probability of the set in its depth-$j$ cylinder tends to
one. The latter property holds almost everywhere on the preimage by
martingale convergence. At $x=z(\xi)$ let $v\in L$ be a unit normal
given by the relative derivative. All zeros $x'$ in that cylinder
and in $A_\mu$ satisfy
\[
 |\langle v,x'-x\rangle|=o(2^{-j})
\]
uniformly, by differentiability and $\|x'-x\|\le\sqrt d\,2^{-j}$.
After rescaling, mass tending to one for $\lambda_{\mu_j}$ lies in a
strip perpendicular to $v$ of width tending to zero. The supports are
bounded, so variance along $v$ tends to zero, contradicting recurrence.
The recurrence property was fixed before considering the zero set.
This proves the first assertion for every such function.

For the second assertion, the ergodic theorem applied to a countable
base gives, for almost every pair, visits by $\mu_j$ to every
neighbourhood of every $\nu\in\mathcal S$ infinitely often. Fix such
a pair with all chosen prefixes of positive mass. Given $\nu$, pass
to a sequence $j\to\infty$ with $\mu_j\to\nu$. Any finite list of
points $p$ of $K_\nu$ is approximated simultaneously by $p_j\in K_{\mu_j}$.
The points $x_j=2^{-j}(a_j+p_j)$ lie in $K_\mu$ within
$\sqrt d\,2^{-j}$ of $x$. Writing $D=Df(x)$, we have
\[
 2^j(f(x_j)-f(x))+DZ_j=Dp_j+o(1).
\]
The translation is common to the whole list and eventually $x_j\in O$.
Thus $DK_\nu$ is approximable from $f(K_\mu\cap O)$ for every $\nu$.
Equation~\eqref{eq:entropytransfer} gives \eqref{eq:deriv}. The choice
of pair was independent of $f$ and $O$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dist}]
For $s=0$ the distance bound is automatic and the pin range is empty.
Suppose $s>0$ and choose $\mu\in\mathcal S$ as in
Lemma~\ref{lem:typical} with affine direction $L$. Put $\tau=\min(1,s)$.
By Theorem~\ref{thm:main} the lines of rank less than $\tau$ are
precisely the lines contained in members of
\[
 \mathcal B=\{W\in\C:r(W)<\tau\}.
\]
For each such $W$, $L\cap W^\perp\ne0$. Indeed, if $P_W$ were
injective on $L$, a fixed linear left inverse there would recover
$Z$ from $P_WZ$ up to a translation depending only on the sampled
measure. One may use the barycentre as origin on each affine hull.
The grid estimates would then give $r(W)=s$.

\topic{All pins on a limiting support}
Fix any $y\in\R^d$. Each $y+W$, $W\in\mathcal B$, intersects $A_\mu$
in at most a proper affine subspace, since a nonzero vector in
$L\cap W^\perp$ supplies a nonconstant linear functional on $A_\mu$
constant on $y+W$. Lemma~\ref{lem:typical} gives zero mass to all
these intersections and to $\{y\}$. Off their countable union the
derivative of $x\mapsto |x-y|$ has row space $\operatorname{span}(x-y)$
of rank $\tau$, by \eqref{eq:growth}. Applying \eqref{eq:deriv} there
gives $\dA D_y(K_\mu)\ge\tau$.

For the stated norm $g$, choose $0\ne u\in L\cap W^\perp$ for each
$W\in\mathcal B$. Away from $y$, the condition $\nabla g(x-y)\in W$
implies $\partial_u g(x-y)=0$. At such a zero $u$ is tangent to the
level surface of $g$. Homogeneity makes this surface a dilate of the
unit sphere and ensures $\nabla g(x-y)\ne0$ by Euler's identity.
The second fundamental form with the convex sign is the tangential
Hessian divided by $|\nabla g|$, so $\partial_u^2g(x-y)>0$.
Hence this is a regular zero of $\partial_u g(\,\cdot-y)$ on $A_\mu$.
The same null-set argument and \eqref{eq:deriv} prove
$\dA D_y^g(K_\mu)\ge\tau$. In dimension one all norms are multiples
of the absolute value. Since $y$ was arbitrary, choose $y\in K_\mu$
and use \eqref{eq:mono} to conclude
\[
 \dA D^g(F)\ge\dA D^g(K_\mu)\ge\dA D_y^g(K_\mu)\ge\tau .
\]

\topic{Pins for the original bounded set}
Now suppose $F$ is bounded. Choose a pair as in the recurrence argument
for \eqref{eq:deriv}, with $\mu\in\mathcal S$. By
Proposition~\ref{prop:transfer} we may approximate $K_\mu$ with errors
tending to zero by $(F-b_i)/t_i$ with $t_i\to0$. The centres $b_i$
approach $F$ in distance, by approximating just one point of $K_\mu$.
Pass to a subsequence so that $b_i\to a\in\overline F$.

Every positive-mass descendant $\mu^u$ admits approximations with
this same limiting centre. Indeed the new scale is $2^{-|u|}t_i$
and the new centre is $b_i+2^{-|u|}t_i a_u$ by the cylinder homothety.
The property is closed on probabilities, by imposing
$t<1/h$ and $|b-a|<1/h$ in \eqref{eq:approxF} for each positive
integer $h$. As the orbit of measure coordinates accumulates on
every $\nu\in\mathcal S$, the property holds for all of them.

Fix $y\ne a$, let $f(x)=|x-y|$ and $e=(a-y)/|a-y|$.
For each $\nu\in\mathcal S$ take its approximating sequence with
centres $b_i\to a$, $t_i\to0$. Uniformly on bounded sets of $p$,
\[
 \frac{f(b_i+t_i p)-f(b_i)}{t_i}=\langle e,p\rangle+o(1)
\]
by continuity of the derivative near $a$. Taking approximating points
$p\in(F-b_i)/t_i$ for any finite list from $K_\nu$ shows that
$\langle e,K_\nu\rangle$ is approximable from $D_y(F)$.
By \eqref{eq:entropytransfer},
$\dA D_y(F)\ge r(\operatorname{span}(a-y))$.
Thus for each $q<\tau$ in the stated range all exceptional pins lie in
\[
 \{a\}\ \cup\!
 \bigcup_{\substack{W\in\C\\ r(W)\le q}}(a+W).
\]
Each such $W$ has $d-\dim W\ge\lceil s-q\rceil$ by
\eqref{eq:growth}, and the singleton also satisfies the bound.
\end{proof}

\end{document}